\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,xcolor}
\usepackage[letterpaper,textwidth=6.32in,top=1.04in,bottom=1.00in,
                headheight=17pt,headsep=13pt,footskip=27pt,centering]{geometry}
\definecolor{PressInk}{HTML}{182D44}
\definecolor{PressBlue}{HTML}{185773}
\definecolor{PressGray}{HTML}{445364}
\definecolor{PressRule}{HTML}{92A7B4}
\usepackage[unicode,hypertexnames=false,colorlinks=true,
    linkcolor=PressBlue,citecolor=PressBlue,urlcolor=PressBlue,
    bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfsubject={Six-party Schmidt ranks and tensor flattenings},
    pdfkeywords={Schmidt rank, tensor geometry, quantum information}}
\allowdisplaybreaks[1]
\newtheoremstyle{press}{.73\baselineskip plus .1\baselineskip}
   {.68\baselineskip plus .1\baselineskip}{\itshape}{}%
   {\color{PressInk}\bfseries}{.}{.55em}{}
\theoremstyle{press}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\hypersetup{pdftitle={Intermediate spaces and sharp local bounds for six-party Schmidt ranks}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\TT}{\mathcal T}
\newtheorem*{transfer}{Rank transfer}
\title[Local bounds for six-party Schmidt ranks]{Intermediate spaces and sharp local bounds for six-party Schmidt ranks}
\author{Jacob Sussman}
\date{December 27, 2026}
\hypersetup{pdfauthor={Jacob Sussman}}
\begin{document}
\begin{abstract}
We study a proposed inequality for seven flattening ranks of a
six-party tensor. In a balanced invertible format, one minimal
transversal rank suffices for the inequality. We describe the structure
forced by two, three and four minima. We also construct invertible tensors
of local dimension $n=q^4$ for which the ratio in the proposed
inequality tends to one, while all four local comparison ratios
grow as $(1+o(1))n$. This constant is optimal for the minimum of
the four ratios among tensors of the same format satisfying the
inequality with the distinguished pair of full rank.
Four low-rank perturbations suffice to impose eight maximal pair
ranks on an invertible counterexample, should one exist. The
unrestricted exponent-four inequality remains open.
\end{abstract}
\maketitle

\section{The question}
For a nonzero tensor on six finite-dimensional spaces let $r_I$ denote
the matrix rank across $I$ and its complement. We use juxtaposition for
tensor products and identify a label with its indexing space. Set
\[
 \TT=\{ABE,ABF,ACE,ACF\},\qquad R=r_{ABC},\qquad h=r_{AD}.
\]
We ask whether
\begin{equation}\tag{H}\label{H}
       R^4\ \le\ h\,r_{BC}r_{EF}\prod_{I\in\TT}r_I .
\end{equation}
Write $\delta$ for the left side divided by the right. Ranks, and
hence $\delta$, multiply under sitewise grouped tensor products.
A wire of size $v$ between two sites is $\sum_{i=1}^v e_i\otimes e_i$
in chosen bases. In a product of wires the rank at a cut is the product
of the sizes of the wires it separates. A single $AD$ wire shows that
four is sharp if valid. In fact the $AD$ wire crosses
each of the four triples and none of the three pair cuts on the right.

\paragraph{Context and scope.}
Cadney, Huber, Linden and Winter~\cite{cadney} studied four-party
rank inequalities. Song, Chen, Sun and Hu~\cite[Theorem 9]{song}
proved the missing four-party inequality, which yields the
symmetric-difference bound below over $\mathbb C$ by grouping.
Cohen~\cite[Theorem 1]{cohen} determined the five-party cone and
gave a representation by maxima of weighted graph cuts.
To see the motivation for \eqref{H}, each edge across $ABC\mid DEF$
is separated by exactly four of the seven cuts on the right.
Thus \eqref{H} holds for products of wires. The same log-rank
inequality holds for coordinatewise maxima of graph cut functions
by taking a graph attaining the target coordinate. The transfer
to arbitrary tensors is the issue. The six-party reduction motivating
this particular question is in the earlier research note~\cite{cone}.
None of the local results below requires the asserted equivalence
with the full cone problem.

Our main example, Theorem~\ref{family}, keeps the ambient dimensions
fixed during the perturbation. Its estimates retain the leading
constant, which is lost on passing to a cone of log ranks.
Theorem~\ref{opposite} is related to the unitary decomposition
of Lorenz and Barrett~\cite[Theorem 3]{lorenz}. We explain the
different hypotheses in Section~\ref{many}.

Our balanced format is an isomorphism
\begin{equation}\label{format}
       T:D E F\longrightarrow A B C,\qquad
       \dim A=\dim D=s,\quad
       \dim B=\dim C=\dim E=\dim F=n.
\end{equation}
Here $D,E,F$ denote domain spaces, dual to the corresponding factors
of the tensor. Thus $R=sn^2$, $r_{BC}=r_{EF}=n^2$. If the four
ranks in $\TT$ equal $t$, then $\delta=s^4 n^4/(h t^4)$.

\begin{theorem}\label{main}
If an invertible target violates \eqref{H} over a field, then
over its algebraic closure there is a violation
in \eqref{format} with all four ranks in $\TT$ equal and
\begin{equation}\label{eight}
      r_{IJ}=sn\qquad(I\in\{A,D\},\ J\in\{B,C,E,F\}).
\end{equation}
In this class one can require arbitrarily large $\delta$. The assertion
does not impose $h=s^2$.
\end{theorem}

The reduction of \cite[Theorem 1]{inv}, if invoked, removes the
invertibility hypothesis on the initial violation. We keep this
earlier result separate so the theorem as stated can be checked here.
The four equalities for $AB,AC,DE,DF$ in \eqref{eight} follow from invertibility. The other
four require an argument. Full rank on a pair means every matrix
on that pair occurs as a linear combination of contractions. This is
stronger than expansion of every proper subspace by a fixed factor
up to a cutoff. We prove the theorem in Section~\ref{perturb}.

\section{A bound using one intermediate space}\label{bounds}
We first record the estimate that turns a single rank comparison
into a proof of \eqref{H}. All the inequalities in this section apply
over every field. Passing to an infinite extension preserves matrix ranks.

\begin{lemma}\label{merge}
For disjoint groups of sites $S,U,V$ and $M>0$, an endomorphism of
the product space at $S$ of nullity at most $M$ produces a tensor with
\[
            r'_{SUV}\le r_{SU}r_{SV}/M.
\]
Also $r_{I\triangle J}\le r_I r_J$ for any sets of sites.
\end{lemma}
\begin{proof}
Here are the contraction arguments used in \cite{cone,flags}.
For a subspace $L$ of the dual at $S$, let $\partial_U L$
be the image after contracting on $L$ and all of $U^*$.
Minimize $\dim\partial_U L-\theta\dim L$ with
$\theta=r_{SU}/M$. Comparison with the full dual bounds the
codimension of a minimizer $L_0$ by $M$ for a nonzero tensor.
For $L\subset L_0$ the increase of the image dimension is at most
$\theta\dim(L_0/L)$. Accumulate the images of $L_0$ under basis
contractions at $V$, one at a time. At each step take $L$ to be
the preimage in $L_0$ of the preceding span. The increment has
dimension $\dim(L_0/L)$. After contracting also at $U$ the
increment is at most $\dim\partial_U L_0-\dim\partial_U L$,
since the contractions commute. Summing gives
$\dim\partial_{UV}L_0\le\theta r_{SV}$. Use a map whose dual image
is $L_0$. Zero tensors are immediate.

For the second assertion we give details of the auxiliary compression.
A subspace of dimension $r$ in $P Q$ projects by separate maps
onto a full product of dimension at least $r/(2(1+\log_2 r))$.
In a basis of $P$ take the spaces of possible $Q$ coefficients at
each position when earlier ones vanish. Their dimensions sum to
$r$. One dyadic class $[j,2j)$ contains $i$ positions with
$ij$ at least the claimed bound. Keep those positions and take
a common map of $Q$ onto dimension $j$ that is surjective on each
selected space. The product of witnessing minors is a nonzero
polynomial. Prescribe the selected coefficients in order.

Apply this on the support of $(I\setminus J)(J\setminus I)$
in a grouped power, leaving those two spaces of dimensions $i,j$
with full joint support. Call them $P,Q$, and put $U=I\cap J$,
$V=(I\cup J)^c$, allowing trivial factors. Apply the first assertion
with $S=P$, $M=i/2$. At least one nonzero functional at $P$
survives, so the $Q$ support still has dimension $j$. Hence
$ij\le2r_{PU}r_{PV}$ before that last projection. The two ranks
are bounded by the original powered ranks at $I,J$.
Taking roots removes the logarithmic and constant losses.
\end{proof}

\begin{proposition}\label{compare}
For an arbitrary tensor,
\begin{equation}\label{one}
 \delta(T)\ \le\ \frac{r_{AC}r_{BD}}{r_{ACF}r_{ACE}} .
\end{equation}
There are four bounds, obtained by exchanging $B,C$ and by
interchanging the two sides via $(A\,D)(B\,E)(C\,F)$.
The other three numerators are $r_{AB}r_{CD}$,
$r_{DF}r_{AE}$ and $r_{DE}r_{AF}$, with the corresponding
denominators $r_{ABE}r_{ABF}$, $r_{ABE}r_{ACE}$ and
$r_{ABF}r_{ACF}$ respectively.
\end{proposition}
\begin{proof}
First suppose the target is invertible in dimensions $a,b,c,d,e,f$
in alphabetical order, with $N=abc=def$. Apply Lemma~\ref{merge}
at $D$ with $A,B$ and $M=d/4$, then at $AB$ with $E,F$
and $M=ab/4$. The first operation leaves both triple bounds for
the second intact. The second acts inside $ABD$. Thus the resulting
$ABD,CD$ ranks are at most $4h r_{BD}/d$ and
$4r_{ABE}r_{ABF}/(ab)$ respectively. The surviving target rank is
at least $N/2$. Symmetric difference and the power trick give
\[
             N d a b\le h r_{BD}r_{ABE}r_{ABF}.
\]
Multiply by $r_{AC}r_{BC}r_{EF}=ac\cdot bc\cdot ef$ to get
$N^4$ on the left, as required.

For clarity, singular targets require no completion here.
On each power of order $m$ compress first the row support and
then the resulting column support onto full products by separate
maps. For three factors, form the successive leading coefficient
spaces on the last two factors along a basis of the first.
Apply the two-factor argument separately to each nonzero coefficient
space, rounding both output dimensions down to powers of two. There
are polynomially many dimension pairs in $m$ for a fixed tensor.
Keep one class carrying at least an inverse polynomial fraction of
the original dimension sum. Common separate maps for that class
exist by the product of minors argument. Prescribe the retained
positions successively as before. Each loss is polynomial in $m$. Denote the resulting target
rank by $N_m\ge R^m/\operatorname{poly}(m)$. Both ambient product
dimensions are at most $R^m$. The two nullity allowances above
can instead be chosen as $N_m/(4ef)$ and $N_m/(4c)$ in the new
dimensions. Now the same computation gives
\[
 N_m^3 \le 32\,efc\, h' r'_{BD} r'_{ABE} r'_{ABF}.
\]
Here primes denote ranks of the compressed tensor before the two
operations. Each pure-side rank is at least its ambient product
dimension divided by a polynomial in $m$, since the full target
rank is at least that fraction of either ambient dimension.
In particular $r'_{AC}r'_{BC}r'_{EF}\ge N_m\,c\,ef/
\operatorname{poly}(m)$. Multiply and take $m$th roots, using
monotonicity under the separate compressions.
\end{proof}

\section{The two orders of contraction}
Here we apply the ordered composition and trace calculation of
\cite{ordered} to the actual intermediate space of a triple cut.
There is no need to choose two compatible flags first.

The motivation for \cite{ordered} came in part from OpenAI's
synthetic arithmetic cohomology. The triangle question in
\cite{sacI} led us to keep track of the order of composition
around a cycle. The disk example in \cite{sacII} distinguishes
the order of a determinant from the individual conditions it counts.
These are analogies. The rank and trace arguments below use only
finite-dimensional linear algebra.

Use the map convention in \eqref{format}, allowing arbitrary
dimensions and singular targets. Write $b=\dim B$, $e=\dim E$,
$f=\dim F$. A rank factorization at $BDE\mid ACF$ gives
\begin{equation}\label{route}
 X:DE\longrightarrow B L,\qquad Z:L F\longrightarrow AC,\qquad
 T=(1_B\otimes Z)(X\otimes 1_F),\quad \ell=\dim L=r_{ACF}.
\end{equation}
Permutations of factors in maps are implicit. Both lists of $\ell$
coefficient tensors are independent. Form the reshaping
$\widetilde X:B^*D\to L E^*$ and put
\[
     S=\im\widetilde X,\quad J=\ker Z,\quad
     u=r_{BD},\quad v=r_{AC},\quad p=r_{ACE}.
\]
Then $\dim S=u$ and $\rk Z=v$, since the other half of a minimal
factorization can be contracted to extract any coefficient.
Reshaping the composite at $BDF\mid ACE$ now gives the identity
\begin{equation}\label{loss}
 p=fu-\dim\big((S F)\cap(J E^*)\big).
\end{equation}
Indeed the image at the intermediate step is $S F$ and the final
map is $Z\otimes 1_{E^*}$. This is an ordinary rank computation.

\begin{transfer}
For the two orders in \eqref{route} and \eqref{loss} one has
\begin{equation}\label{transfer}
            b(fu-p)\ \le\ e(b\ell f-R).
\end{equation}
In particular $R=b\ell f$ implies $p=fu$.
\end{transfer}
\begin{proof}
The loss in \eqref{loss} is at most $e\dim J$.
The target factors through $b$ copies of $Z$, so that
$R\le b\,\rk Z=b(\ell f-\dim J)$. Multiply the first inequality
by $b$ and the second defect bound by $e$.
\end{proof}

More generally, write $Z^{[i]}$ for $i$ independent copies of a
map $Z:V\to W$. Take arbitrary maps $A_0,B_0$ with targets
$V^{\oplus b},V^{\oplus e}$ respectively. The same proof gives
\[
 b\big(\rk B_0-\rk(Z^{[e]} B_0)\big)
 \le e\big(b\dim V-\rk(Z^{[b]} A_0)\big).
\]
In \eqref{transfer} take $V=LF$, $A_0=X\otimes 1_F$ after
reordering, and $B_0=\sigma(\widetilde X\otimes 1_F)$ for the
coordinate shuffle $\sigma$ from $(LE^*)F$ to $E^*(LF)$.
This formulation isolates the linear algebra from the tensor notation.

\begin{theorem}\label{tests}
Each of the following conditions suffices for \eqref{H}.
\begin{enumerate}
\item The intersection in \eqref{loss} has dimension at most
$u(\ell f-v)/\ell$.
\item For every subspace $P\subset L$, one has
$\dim Z(PF)\ge (v/\ell)\dim P$.
\item For every subspace $P\subset L$, one has
$\dim(S\cap P E^*)\le (u/\ell)\dim P$.
\item $v=\ell f$, or $u=\ell e$, or $R=\ell bf$.
\end{enumerate}
In \eqref{format}, equality of any one of the four triple ranks
with $s$ suffices. There are no restrictions on $h$ or on the
other three triple ranks in this assertion.
\end{theorem}
\begin{proof}
The first condition is $\ell p\ge uv$ by \eqref{loss}. Apply
Proposition~\ref{compare}. For the second, order a basis of $E^*$
and take the successive leading subspaces $P_i\subset L$ of $S$.
An element of the intersection with earlier coefficients zero has
its next coefficient in $J\cap P_i F$. Hence the intersection has
dimension at most
\[
    \sum_i\dim(J\cap P_i F)
          \le (f-v/\ell)\sum_i\dim P_i=(f-v/\ell)u .
\]
For the third, reverse the roles of $J,S$ by taking leading
coefficients of $J$ along $F$. This gives the bound
$(u/\ell)\dim J$. In the fourth condition the first two alternatives
give $J=0$ or $S=L E^*$ respectively. If $R=\ell b f$, the
intermediate space $B L F$ is fully used and $Z$ is injective.
In \eqref{format}, $sn^2\le\ell n^2$ gives $\ell\ge s$, and equality
is precisely this last case. Relabeling treats the other triples.
\end{proof}

\begin{corollary}\label{quant}
For a violation with $\delta(T)=\Delta>1$, both density tests in
Theorem~\ref{tests} fail quantitatively. There exist nonzero
$P,Q\subset L$, possibly different, such that
\[
 \frac{\dim Z(PF)}{\dim P}\le\frac v{\ell\Delta},
 \qquad
 \frac{\dim(S\cap Q E^*)}{\dim Q}\ge
 \frac u\ell\left(1+\frac{v(1-1/\Delta)}{\ell f-v}\right).
\]
These conclusions apply to all four choices of intermediate triple
and also to the reversed presentations.
\end{corollary}
\begin{proof}
We have $p\le uv/(\ell\Delta)$ and $\ell f>v$.
The first leading coefficient argument gives
$p\ge\sum_i\dim Z(P_iF)$, so take a weighted average. The second
bounds the intersection by $\dim J$ times the largest density of
$S$. Use \eqref{loss} and divide by $\ell f-v$.
\end{proof}

\paragraph{An ordered trace over the complex numbers.}
Choose product inner products on $L,E^*,F$. Let $P_0,Q_0$ be
the orthogonal projections onto $S,J$ respectively. Extend them
by identities and write $K=P_0 Q_0 P_0$ on $L E^* F$.
The intersection dimension in \eqref{loss} is
$\lim_{j\to\infty}\Tr K^j$. Indeed $K$ is a positive contraction
and equality in the two projection norm bounds characterizes its
one-eigenspace. Put $M=\Tr_{E^*}P_0$ and $N=\Tr_F Q_0$ on $L$,
where the partial traces are unnormalized. Taking the trace in
product bases gives
\begin{equation}\label{trace}
 \Tr K-\frac{u\dim J}{\ell}
  =\Tr\left[(M-uI/\ell)(N-(\dim J)I/\ell)\right].
\end{equation}
A nonpositive right side suffices for \eqref{H}. A positive right
side can also suffice if the reduction from $\Tr K$ to the limiting
trace pays for it. For example the first reduction is
$\Tr(K-K^2)=\tfrac12\|P_0Q_0-Q_0P_0\|_{\rm HS}^2$, by expansion.
Section~\ref{stress} exhibits positive excess that no number of
iterations or changes of inner product can remove for these tests.

\section{When more than one triple is minimal}\label{many}
Call two members of $\TT$ adjacent when their labels after $A$
agree in one position. Opposite members agree in neither.
All classifications here are up to separate basis changes at
the six sites, including a choice of factorization of a single
site. We use \eqref{format} throughout.

\begin{theorem}\label{adjacent}
For two adjacent minima, relabel so that $r_{ACF}=r_{ACE}=s$.
Then $n\mid s$ and a size-$n$ wire joins $D$ to $B$. The remaining
map $D' E F\to A C$ is an arbitrary isomorphism, with $\dim D'=s/n$.
If also $r_{ABF}=s$, there is a second size-$n$ wire from $F$ to $A$.
The remainder is an arbitrary isomorphism $D'E\to A'C$, with
$\dim D'=\dim A'=s/n$.

All four ranks equal $s$ if and only if $n^2\mid s$ and the tensor
consists of size-$n$ wires on $BD,CD,AE,AF$ and a size-$s/n^2$
wire on $AD$. In this case $h=n^4$ and \eqref{H} is an equality.
\end{theorem}
\begin{proof}
In \eqref{route}, $\ell=s$ forces $X,Z$ both invertible, so
\eqref{loss} gives $s=n r_{BD}$. Let $W\subset B D^*$ be the
$BD$ support. Contraction defines a surjection $B^*\otimes W\to D^*$
by full support at $D$. Both dimensions are $s$, so it is an
isomorphism. With $D^*=B^*\otimes W$ in this identification, the
inclusion of $W$ in $B D^*$ sends $w$ to
$\sum_i b_i\otimes b_i^*\otimes w$. This proves the first wire
description. Conversely such a wire and any indicated isomorphism
give both claimed ranks by taking complements and counting dimensions.

The pair $ACF,ABF$ gives $r_{AF}=s/n$ by the same argument with the
sides exchanged. Removing the $BD$ wire preserves this rank, so the
same dimension argument factors out the $AF$ wire. Conversely any
isomorphism $U:D'E\to A'C$ with these two wires gives the three
minima. The remaining rank is $r_{ABE}=n^2 r_{A'E}(U)$. Its
minimality gives $r_{A'E}(U)=s/n^2$, forcing the $AE$ wire since
$A'$ has dimension $s/n$ and $E$ has dimension $n$. What remains
is an isomorphism from $D'$ to a product of dimensions $s/n^2$
and $n$. Choose a basis of $D'$ using this isomorphism. This gives
the last two wires. Counting separated wires proves the converse
and the claimed equality.
\end{proof}

For the two opposite minima the structure concerns algebras of
operators on $D$. In the complex unitary case the two support
inclusions in the following proof express the absence of influence
from $F$ to $B$ and from $E$ to $C$. With inputs $(E,D,F)$ and
outputs $(B,A,C)$, Lorenz and Barrett~\cite[Theorem 3]{lorenz}
obtain a direct sum of tensor products after splitting the middle
systems. The coefficient-algebra argument is related to the
support algebras of Gross, Nesme, Vogts and Werner~\cite{gnvw}.
Here conjugation uses an inverse. There is no assumption of
closure under adjoints, so we pass to simple quotients. We give the details, since simultaneous changes
on $B C$ or on $E F$ would not be allowable local operations.

\begin{theorem}\label{opposite}
Suppose $r_{ACF}=r_{ABE}=s$. Over an algebraic closure there are flags
of $D,A$ of equal successive dimensions making $T$ block upper
triangular. Every diagonal map is a product of isomorphisms
\[
             D_1 E\longrightarrow A_1 B,\qquad
             D_2 F\longrightarrow A_2 C
\]
for suitable tensor factorizations of the corresponding source and
target flag quotients at $D,A$. In particular if $T$ admits no
nontrivial such triangular splitting, the whole map is this product.
\end{theorem}
\begin{proof}
The first minimum gives the two invertible maps in \eqref{route}.
Thus pulling an output endomorphism of $B$ back by $T$ gives an
operator on $DE$ tensored with $I_F$. The other minimum gives the
opposite order of interaction, so the pullbacks from $C$ act only
on $DF$. Both families commute with one another. Expand them in
matrix units at $E$ and $F$ respectively, and let $\mathcal B$ and
$\mathcal C$ be the unital algebras generated by their respective
coefficients on $D$. Comparing coefficients at $EF$ shows
$[\mathcal B,\mathcal C]=0$.

Take a composition series on $D$ for the algebra they generate.
For every member $D_i$ the image of $D_i E F$ under $T$ is invariant
under $\End(B C)$ and hence equals $A_i B C$ for some $A_i\subset A$.
This follows by applying matrix units. Invertibility gives
$\dim A_i=\dim D_i$. The pullback formulas pass to the successive
quotients. On any one quotient, again called $D$, the two commuting
algebras act jointly irreducibly.

For completeness choose a simple $\mathcal B$-submodule $H$ in $D$.
Its images under $\mathcal C$ are zero or isomorphic copies of $H$.
Their sum is all of $D$ by joint irreducibility. A direct sum of
such copies can be chosen by successively adjoining a copy outside
the old sum. Over the algebraic closure $\End_{\mathcal B} H$
consists of scalars, by taking an eigenvalue and its invariant
eigenspace. Hence $D=H\otimes K$ with $\mathcal B$ acting only on $H$
and $\mathcal C$ only on $K$.

The pullback of the full matrix algebra of $B$ now acts on $H E$,
and that of $C$ on $K F$. A unital action of $\End(B)$ on $H E$
identifies $H E$ with $A_1 B$ by taking the image of a diagonal
matrix unit for $A_1$ and transporting it by the other matrix units.
Similarly $K F$ identifies with $A_2 C$. In these identifications
the quotient map intertwines both full matrix algebras. It is
therefore an isomorphism $A_1 A_2\to A$ tensored with $I_{BC}$,
again by matrix units. Absorb it in the choice of factorization of
the target quotient at $A$.
\end{proof}

\begin{remark}
The conclusion is triangular. The proof does not remove upper
off-diagonal blocks. In particular an arbitrary nonunitary
isomorphism is not being treated as a unitary circuit.
\end{remark}

\section{Forcing all eight pair ranks}\label{perturb}
For a singular starting target the additional completion result in
\cite[Theorem 1]{inv} uses the noncommutative rank criterion
\cite{iqs}. The seven weights $1/4$ satisfy the exact-cover hypothesis
of that result by the edge count in Section~1.
From an invertible violation take the
product of the eight relabelings generated by $(B\,C),(E\,F)$ and
$(A\,D)(B\,E)(C\,F)$. This preserves invertibility and raises
$\delta$ to the eighth power. The group orbits of the sites are
$\{A,D\}$ and $\{B,C,E,F\}$, and the four triples are transitive
up to taking complements. We obtain \eqref{format} with common
triple rank $t$. The rest of the proof is independent of completion.

\begin{lemma}\label{basic}
In this format $t\ge s$, $t\ge n$, and $h t^2\ge s^2n^2$.
\end{lemma}
\begin{proof}
The first bound follows from \eqref{route}, and the second by
symmetric difference of $ABE,ABF$. Project at $AB$ with $E,F$
using $M=sn/2$ in Lemma~\ref{merge}. The target keeps at least
half its rank. The $CD$ rank becomes at most $2t^2/(sn)$,
and the $ABD$ rank stays at most $hn$ since the operation is
inside $ABD$. Symmetric difference gives $sn^2/2\le2ht^2/s$.
Apply this on powers and take roots.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $x=\min(s,n,h)$. Then
\begin{equation}\label{budget}
                    s\sqrt{n/x}\le t .
\end{equation}
For $x=n$ use $t\ge s$, for $x=s$ use $t\ge\max(s,n)$, and for
$x=h$ use the third bound of Lemma~\ref{basic} and $n\ge1$.
Take an even power $m$ and put
\[
       S=s^m,\quad N=n^m,\quad X_0=x^m,\quad w=\lceil S/X_0\rceil.
\]
We construct a correction with $BD$ rank $SN$. Use a product of
the following wires, keeping $C$ at a single fixed vector.
\[
\begin{array}{c|ccc}
 \text{pair}&AD&DE,\ DF&BE,\ BF\\ \midrule
 \text{size of each wire}&w&\sqrt{X_0}&\sqrt N
\end{array}
\]
The $A$ space used has dimension $w\le S$. The $E,F$ spaces
used each have dimension $\sqrt{X_0N}\le N$. The $D$ space
initially has dimension $wX_0\ge S$. Apply a surjection there to
dimension $S$ and embed the remaining spaces at their own sites.
Before the surjection all wires cross $BD$ and the row space is
full. Thus the new $BD$ rank is exactly $SN$.
Before or after the surjection the following upper bounds hold.
\[
     r_{AD}\le X_0,\qquad
     r_I\le w\sqrt{X_0 N}\le 2t^m\quad(I\in\TT),\qquad
     r_{ABC}\le w N .
\]
Indeed each transversal cuts the $AD$ wire and one of each
of the two equal-size wire pairs in the table. The inequality uses
$w\le2S/X_0$ and \eqref{budget}.

Relabel to obtain one correction for each of $BD,CD,AE,AF$.
Add independent scalar multiples of them to the power of the
original tensor. The target determinant is nonzero at the zero
parameter. For each of the four pairs a maximal minor has a nonzero
pure leading coefficient in its own parameter. The product of these
five polynomials is nonzero and the field is infinite. Thus there
is a common choice keeping all five ranks full. The remaining
four ranks in \eqref{eight} are automatic. By subadditivity,
\[
       h_{\rm new}\le5h^m,\qquad
       r_{I,\rm new}\le9t^m,\qquad
       \delta_{\rm new}\ge\frac{\delta(T)^m}{5\cdot9^4}.
\]
The total target rank of the corrections is at most $4wN$,
a fraction at most $8/(nx)^m$ of $SN^2$. A violation needs
$n>1$ by $t\ge s$. Finally repeat the eightfold symmetrization
to equalize the four triple ranks. This preserves all the full
pair ranks and raises the new ratio to its eighth power.
\end{proof}

\section{How far can the local comparisons fail?}\label{stress}
Write $D_1,\ldots,D_4$ for the four ratios on the right of
Proposition~\ref{compare}, including its relabelings. These ratios
can simultaneously grow on tensors that approach equality in
\eqref{H}. Thus no constant independent of dimension can bound even the
smallest of the four ratios on this family.

\begin{theorem}\label{family}
For every $q\ge2$ over any infinite field there is an isomorphism
in \eqref{format} with $s=n=q^4$, all pair ranks in \eqref{eight}
full, $h=n^2$, and
\begin{align}
 n^{3/2}\le r_I&\le n^{3/2}+4n\qquad (I\in\TT),\label{range}\\
 (1+4/\sqrt n)^{-4}\le\delta(T)&\le1,\qquad
  \frac{n}{(1+4/\sqrt n)^2}\le D_i\le n\qquad(1\le i\le4).
\end{align}
The order and asymptotic leading constant of the last lower bound
are sharp for $\min_i D_i$ among tensors of this format satisfying
\eqref{H} with full $AD$ rank.
\end{theorem}
\begin{proof}
Begin with a product of wires of sizes $q^2$ at $BD,CD,AE,AF$
and $q$ at $BE,BF,CE,CF$. Every site has dimension $n$ and all
wires cross the target. At each transversal two wires of each
size are cut, giving $q^6=n^{3/2}$. The $AD$ rank is $q^8=n^2$.
Use the four corrections of Section~\ref{perturb} with
$S=N=X_0=n$ and $w=1$. Each costs exactly $n$ on every transversal.
In addition to the earlier five minors preserve a maximal $AD$
minor and a size-$q^6$ minor at each transversal by their nonzero
constant terms. This proves \eqref{range}. The bounds follow by
substitution, since each numerator of $D_i$ is $n^4$.
Finally in this format the product of the four ratios equals
$n^{16}/(\prod_{I\in\TT}r_I)^2$ when the eight pair ranks are full,
and is at most that quantity otherwise. Inequality \eqref{H} with
$h=n^2$ gives $\prod_I r_I\ge n^6$, so $\min_i D_i\le n$.
For a direct proof of this last bound, one of the two disjoint
products $r_{ABE}r_{ABF},r_{ACE}r_{ACF}$ is at least $n^3$.
The associated numerator is at most $n^4$.
\end{proof}

The minors argument is an existence proof. It uses no assertion
about the ranks of a random specialization. For any fixed instance
with $D_i>1$ all four numbers on power $j$ are exactly $D_i^j$.
By \eqref{loss} each corresponding intersection exceeds its test
threshold on every power, even when the intermediate spaces are
factored anew. Changing the inner products in \eqref{trace} cannot
alter the limiting intersection. This obstruction concerns a
different set of projections from the canonical flags in \cite{returns}.

\section{Remaining question and checks}
In the class of Theorem~\ref{main} the open inequality is
$t\ge sn/h^{1/4}$. The new maximal pair ranks do not force it by
Proposition~\ref{compare}. In particular, the examples of
Theorem~\ref{family} show that a large local loss need not signal any
violation. A remaining issue is to control the four intermediate
factorizations together, including the $AD$ support shared by them.

For $q=2$ take the wire order $BD,CD,AE,AF,BE,BF,CE,CF$
for the base, and add the $BD,CD,AE,AF$ corrections with coefficients
$2,3,5,7$ respectively. In each correction take the four edges in
lexicographic order of their endpoints, first on the indicated pair
and then on the disjoint pair used to receive the wires. Use
lexicographic coordinates on every site and the first basis vector
for each unused factor. The supplied elimination over $\mathbb F_{1009}$
finds $R=4096$, each designated two-site rank equal to $256$
and all four transversal ranks equal to $128$. Each is at its
corresponding ambient or subadditive upper bound, so the same ranks
hold over $\mathbb Q$ and $\mathbb C$. This gives $\delta=1/16$
and $D_i=4$ for every $i$. Closeness to equality is an asymptotic
statement as $q$ increases.

The \href{https://github.com/jacobalansussman/six-party-schmidt-ranks/blob/6d5e2479e93af2a318eeb28f9856ab4815ccf055/checks/check.py}{exact arithmetic program}
also checks examples of the intermediate rank formula and the
minimal cases. Its finite tests cannot settle \eqref{H}.

\paragraph{Scope of the formalization.}
The companion \href{https://github.com/jacobalansussman/six-party-schmidt-ranks/blob/6d5e2479e93af2a318eeb28f9856ab4815ccf055/Solution.lean}{Lean development}
uses ordinary finite-dimensional linear maps. In namespace
\texttt{SchmidtRoutes}, \texttt{loss} gives the image--kernel identity,
\texttt{twoOrders} proves the general comparison above,
and \texttt{routeBound} and \texttt{oneMinimum} specialize it to a
reshaped family of copies. The final disjoint-product estimate in
Theorem~\ref{family} is \texttt{sharpBound}. Identifying these maps
with tensor unfoldings, proving Proposition~\ref{compare}, constructing
the tensors, and the classification arguments remain informal.

\paragraph{Reproducibility and authorship.}
The manuscript, formal statements, proofs and numerical checks are
available at
\begin{center}
\href{https://github.com/jacobalansussman/six-party-schmidt-ranks}{\nolinkurl{github.com/jacobalansussman/six-party-schmidt-ranks}}.
\end{center}
This article revises the author's earlier working note on intermediate
spaces and equality cases.
OpenAI's ChatGPT assisted with developing proofs, writing and revising
the manuscript, searching the literature, and producing the numerical
and Lean code under the author's direction. The manuscript has not
undergone independent peer review.


\begin{thebibliography}{99}
\raggedright
\bibitem{cadney} J.~Cadney, M.~Huber, N.~Linden and A.~Winter,
\emph{Inequalities for the ranks of quantum states},
\href{https://arxiv.org/abs/1308.0539}{arXiv:1308.0539}.
\bibitem{song} Z.~Song, L.~Chen, Y.~Sun and M.~Hu,
\emph{A complete picture of the four-party linear inequalities in
terms of the 0-entropy},
\href{https://arxiv.org/abs/2105.07679}{arXiv:2105.07679}.
\bibitem{cohen} O.~I.~Cohen, \emph{The five-party Schmidt-rank cone
and four-party R\'enyi-0 inequalities},
\href{https://arxiv.org/abs/2612.33726}{arXiv:2612.33726}.
\bibitem{lorenz} R.~Lorenz and J.~Barrett,
\emph{Causal and compositional structure of unitary transformations},
\href{https://arxiv.org/abs/2001.07774}{arXiv:2001.07774}.
\bibitem{gnvw} D.~Gross, V.~Nesme, H.~Vogts and R.~F.~Werner,
\emph{Index theory of one dimensional quantum walks and cellular automata},
\href{https://arxiv.org/abs/0910.3675}{arXiv:0910.3675}.
\bibitem{iqs} G.~Ivanyos, Y.~Qiao and K.~V.~Subrahmanyam,
\emph{Constructive non-commutative rank computation is in deterministic
polynomial time}, ITCS 2017, LIPIcs 67, 55:1--55:19,
\href{https://doi.org/10.4230/LIPIcs.ITCS.2017.55}{doi:10.4230/LIPIcs.ITCS.2017.55}.
\bibitem{cone} Jacob~Sussman,
\emph{Three against three in the Schmidt-rank cone},
working note 31, December 2026.
\bibitem{inv} Jacob~Sussman,
\emph{Invertible witnesses for tensor rank inequalities},
working note 34, December 2026.
\bibitem{flags} Jacob~Sussman,
\emph{Two filtrations of one invertible tensor},
working note 37, December 2026.
\bibitem{returns} Jacob~Sussman,
\emph{Pair symmetry and ordered traces for six-party Schmidt ranks},
working note 55, December 2026.
\bibitem{ordered} Jacob~Sussman,
\emph{Ordered products and moving quotients in finite dimension},
working note, December 2026.
\bibitem{sacI} OpenAI,
\emph{Synthetic arithmetic cohomology I. Construction and Riemann--Roch},
OpenAI Math Release, December 25, 2026,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-I-Construction-and-Riemann-Roch-December-25-2026/build/main.tex#L9459-L9486}{``What the deletions give on graphs with cycles.''}
\bibitem{sacII} OpenAI,
\emph{Synthetic arithmetic cohomology II. Comparison to Galois cohomology},
OpenAI Math Release, December 25, 2026,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-II-Comparison-to-Galois-cohomology-December-25-2026/build/main.tex#L34560-L34571}{``What a disk measures.''}
\end{thebibliography}
\end{document}